\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage[unicode,breaklinks,hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={An all-time Aluthge bound uniform in two joining entries},pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 1; 4 November 2026; provisional candidate result}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\kn}[1]{\norm{#1}_{K^{-1}}}
\newcommand{\Zref}{Z_{\mathrm{ref}}}

\newcommand{\T}{\mathcal T}
\newcommand{\suppname}{\nolinkurl{ALUTHGE_INPUT_BOX_METHODS_SUPPORT_VERSION_1.zip}}
\PaperTitle{An all-time Aluthge bound uniform in two joining entries}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{4 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Using the retained finite and whole-chart center premises, we give a candidate
Frobenius error bound for ordinary half-Aluthge iteration
on Jordan blocks of sizes $(1,1,2)$ when the two joining entries vary
independently in $[255/32768,257/32768]$. In a specified moving triangular
gauge, the scaled discrete orbit stays within $1/4$ of its own
entrance-normalized bidiagonal reference at every integer time $m\ge128$.
The argument transfers an existing rigorous center computation to the full
rectangle. A positive-definite lift of the exact iteration preserves an
initial order comparison without accumulating error in time; a Cholesky
estimate converts that comparison to the required gauge bound. Logarithmic
non-expansion controls the input-dependent references. Reusing the center
receipts with a sharper tail composition gives a total allowance
$526607/2125000<1/4$. A rational checker verifies the numerical composition
conditional on the written analytic arguments and inherited enclosure contracts.
\end{abstract}
\PaperAssuranceStatus{The principal result is a provisional candidate,
conditional on the retained center enclosures and their analytic contracts.
It is supported by a written proof, exact rational checks and inherited rigorous
ball calculations. Claude's adversarial review and focused readback found no load-bearing
defect within their examined scope while accepting the center computations
on trust; the readback confirmed the required exposition repairs. No human mathematical examination, complete formal
verification or independent rigorous regeneration of those computations is
recorded. The remaining analytic and implementation trust assumptions keep the
result provisional.}

\section{Introduction}
A numerical certificate for one Aluthge orbit does not automatically cover
nearby initial matrices, especially at arbitrarily late observation times.
An error bound obtained by iterating a local Lipschitz estimate can grow with
the number of steps. Direct interval propagation of a rectangle can instead
lose its useful enclosure through repeated dependence on the same inputs.
The problem here is to cover a small but genuine two-dimensional input set
for all future times, while retaining the numerical accuracy of an existing
fixed-input certificate.

The center companion \cite{Center} gives a candidate all-time bound for
joining entries $u=v=1/128$, supported by a finite ball computation and an
analytic tail argument. This note contributes the explicit uniform extension
in Theorem~\ref{thm:main}. Each input is compared with its own reference;
the reference is not held fixed while the joins change. The new argument
does not run a grid of family trajectories and does not assume that a
family of orbits enters the center's tail chart.

The central observation is an exact lift. If $S_m$ is the accumulated positive
upper triangular conjugator, then $H_m=S_m^T S_m$ obeys
\[
 H_{m+1}=H_m\#(A^T H_m A),
\]
with one fixed matrix $A$ and the ordinary geometric mean $\#$. Order
monotonicity and homogeneity preserve the same comparison constants at every
step. The main bridge is then quantitative: an upper triangular matrix with
positive diagonal whose Gram matrix is close to the identity is itself close
to the identity. The positivity and triangularity cannot be omitted.

The geometric-mean properties are standard; see Lawson and Lim
\cite[Section 2, Lemma 2.1]{LawsonLim}. We prove the properties used below
to make the transfer inspectable. Matrix-mean formulations of Aluthge-type
transformations are also established context: Yamazaki's accessible account
\cite[Sections 1--3]{YamazakiRIMS} and journal abstract \cite{Yamazaki2021}
describe such generalizations. We do not claim a new theory of operator
means, general convergence, or priority for a positive-definite viewpoint.
The contribution is the evaluated rectangle certificate, its same-gauge
transfer and its explicit dependence on the center premises.

The intended reader knows positive-definite matrices and Loewner order,
polar and Cholesky factors, matrix norms, finite-dimensional ODE theory and
the enclosure interpretation of interval arithmetic. Section~\ref{sec:statement}
states the exact claim. Section~\ref{sec:lift} transfers the discrete orbits;
Section~\ref{sec:reference} constructs and compares their references.
Section~\ref{sec:center} reconstructs the improved center allowance from the
retained computation. Section~\ref{sec:finish} combines the three bounds.
Section~\ref{sec:certificates} identifies what the executable checks establish.

\section{The input family and the bound}\label{sec:statement}
For $A=U|A|$ in polar form, the ordinary half-Aluthge transform is
$\Delta(A)=|A|^{1/2}U|A|^{1/2}$. On real strictly upper triangular matrices
define the moving triangular-gauge map
\begin{equation}\label{eq:map}
 \T(N)=RNR^{-1},\qquad
 R^T R=\bigl((I+N)^T(I+N)\bigr)^{1/2},
\end{equation}
where $R$ is upper triangular with positive diagonal. The square root is
the positive-definite one. This is well defined because $I+N$ is invertible.
Indeed, if $P=|I+N|$ and $V=P^{1/2}R^{-1}$, then $V$ is orthogonal and
$\Delta(I+N)=V(I+\T(N))V^T$. Orthogonal equivariance gives the same
interpretation at subsequent steps.

Set $\delta=1/128$ and
\begin{equation}\label{eq:box}
 \mathcal B=\left[\frac{255}{32768},\frac{257}{32768}\right]^2,
 \qquad
 N_0(u,v)=\begin{pmatrix}
 0&u&0&0\\0&0&v&0\\0&0&0&1\\0&0&0&0
 \end{pmatrix},\qquad N_m(u,v)=\T^m(N_0(u,v)).
\end{equation}
The two coordinates vary independently, including the endpoints. Before the
two joins are inserted the block sizes are $(1,1,2)$. Write a superscript
$c$ for the center $(\delta,\delta)$.

For vectors use the positive-definite metric
\begin{equation}\label{eq:metric}
 K=\begin{pmatrix}1&-1/2&0\\-1/2&1&-1/2\\0&-1/2&1\end{pmatrix},\quad
 K^{-1}=\begin{pmatrix}3/2&1&1/2\\1&2&1\\1/2&1&3/2\end{pmatrix},\quad
 \kn{\theta}^2=\theta^T K^{-1}\theta.
\end{equation}
Let $z(\tau;u,v)$ be the positive entire solution of
\begin{equation}\label{eq:LV}
 z_i'=z_i(1-(Kz)_i),\qquad
 z_1\sim\frac{u^2}{4}e^\tau,\quad
 z_2\sim\frac{v^2}{8}e^{3\tau/2},\quad z_3\longrightarrow1
 \quad(\tau\longrightarrow-\infty).
\end{equation}
Existence and uniqueness within the positive class are proved in
Section~\ref{sec:reference}. Define $\Zref(\tau;u,v)$ to be strictly upper
bidiagonal with first links $2\sqrt{z_i(\tau;u,v)}$. All its higher entries
are zero. Thus the reference depends on both joins with the stated past
normalization, not just on their ratio.

\begin{theorem}[Uniform candidate bound; IB-T1]\label{thm:main}
Assume premises (1)--(4) of Section~\ref{subsec:centerpremises}, including
their stated enclosure contracts. Then for every
$(u,v)\in\mathcal B$ and every integer $m\ge128$,
\begin{equation}\label{eq:main}
 \norm{\sqrt m\,N_m(u,v)-\Zref(\log m;u,v)}_F
 \le\frac{526607}{2125000}<\frac14.
\end{equation}
\end{theorem}

The comparison is in the gauge~\eqref{eq:map}. It is not a comparison in a
fixed original basis. No uniformity in larger input boxes, other block sizes,
complex phases or a changing lower observation time is asserted.

\section{Transfer of the discrete orbits}\label{sec:lift}
\subsection{The exact positive-definite lift}
For positive-definite real symmetric matrices define
\[
 H\# B=H^{1/2}(H^{-1/2}BH^{-1/2})^{1/2}H^{1/2}.
\]
The facts needed here are congruence invariance, common homogeneity and joint
order monotonicity. One short argument supplies all three. The matrix $H\#B$
is the greatest symmetric $X$ in Loewner order for which
\begin{equation}\label{eq:blockPSD}
 \begin{pmatrix}H&X\\X&B\end{pmatrix}\succeq0.
\end{equation}
After congruence by $\operatorname{diag}(H^{-1/2},H^{-1/2})$, write
$Y=H^{-1/2}XH^{-1/2}$ and $C=H^{-1/2}BH^{-1/2}$.
The Schur complement is $C\succeq Y^2$. Square-root monotonicity gives
$Y\preceq |Y|\preceq C^{1/2}$, and equality is feasible at $Y=C^{1/2}$.
This proves the characterization. Enlarging both diagonal blocks preserves
every old feasible $X$, which proves monotonicity. Applying a common
invertible congruence, or multiplying both blocks by a positive scalar,
proves the other two properties. The square-root monotonicity used here is
the usual Loewner--Heinz fact; it follows, for example, from inverse order
and the spectral integral
\[
 X^{1/2}=\frac1\pi\int_0^\infty X(X+sI)^{-1}s^{-1/2}\,ds.
\]
These are standard matrix-mean arguments \cite{LawsonLim}.

\begin{lemma}[Exact lift and persistent order]\label{lem:lift}
Fix an invertible real matrix $A$. Starting with an invertible upper
triangular $S_0$ with positive diagonal, set
\[
 T_m=S_mAS_m^{-1},\quad
 R_m^TR_m=(T_m^TT_m)^{1/2},\quad S_{m+1}=R_mS_m,
\]
where $R_m$ is upper triangular with positive diagonal. Then
\begin{equation}\label{eq:lift}
 H_m=S_m^TS_m\quad\Longrightarrow\quad
 H_{m+1}=H_m\#(A^TH_mA).
\end{equation}
For two such sequences built from the same $A$, if
$c_-H_0^c\preceq H_0\preceq c_+H_0^c$ with $0<c_-\le c_+$, then
$c_-H_m^c\preceq H_m\preceq c_+H_m^c$ at every integer $m\ge0$.
\end{lemma}
\begin{proof}
We have $T_m^TT_m=S_m^{-T}(A^TH_mA)S_m^{-1}$.
Congruence by $S_m^{-1}$ changes $H_m$ to $I$ and $A^TH_mA$ to
$T_m^TT_m$. Hence
\[
 H_m\#(A^TH_mA)=S_m^T(T_m^TT_m)^{1/2}S_m
              =S_{m+1}^TS_{m+1}.
\]
The map $H\mapsto H\#(A^THA)$ is order preserving and homogeneous of
degree one. Induction preserves the same constants $c_-,c_+$; no new factor
is introduced at a later step.
\end{proof}

The common matrix $A$ in this lemma matters. We do not assume that diagonal
similarity commutes with the nonlinear Aluthge map.

\subsection{Encoding the entire rectangle}
Take $A=I+N_0^c$, and put
\begin{equation}\label{eq:diagonal}
 \alpha=u/\delta,\quad\beta=v/\delta,\quad
 \widehat S_0=\operatorname{diag}(\alpha\beta,\beta,1,1),\quad r=256/255.
\end{equation}
Then $\widehat S_0 A\widehat S_0^{-1}=I+N_0(u,v)$. The rectangle gives
$r^{-1}\le\alpha,\beta\le257/256<r$. The ratios of diagonal entries of
$\widehat S_0$ are among $1,\alpha,\beta,\alpha\beta$ and their inverses, so each
is at most $r^2$. If $s_{\min},s_{\max}$ are its smallest and largest
diagonal entries, set $S_0=\widehat S_0/\sqrt{s_{\min}s_{\max}}$.
Its diagonal entries lie in $[r^{-1},r]$, and its conjugation is unchanged.
For example, at the upper-right corner $\alpha=\beta=257/256$, writing
$t_+=257/256$ gives $\widehat S_0=\operatorname{diag}(t_+^2,t_+,1,1)$ and
$S_0=\operatorname{diag}(t_+,1,t_+^{-1},t_+^{-1})$. The same ratio
argument above covers mixed corners and every interior point without
subdividing the rectangle.
For the center use $S_0^c=I$. Lemma~\ref{lem:lift} gives
\[
 r^{-2}H_m^c\preceq H_m\preceq r^2H_m^c.
\]
Both sequences produce exactly their requested triangular-gauge orbits.
Consequently, with $Q_m=S_m(S_m^c)^{-1}$,
\begin{equation}\label{eq:Q}
 r^{-2}I\preceq Q_m^TQ_m\preceq r^2I,\qquad
 N_m(u,v)=Q_mN_m^cQ_m^{-1},\qquad \norm{Q_m^{-1}}_2\le r.
\end{equation}
This argument uses only inequalities at each input; it requires no
differentiability of $s_{\min}$ or $s_{\max}$ as functions of the joins.

\subsection{From order to the triangular gauge}
An estimate on $Q_m^TQ_m$ would not put an arbitrary $Q_m$ close to $I$:
an orthogonal matrix is an immediate obstruction. The upper positive
Cholesky gauge removes precisely that ambiguity.

\begin{lemma}[Quantitative gauge bound]\label{lem:gauge}
Every upper triangular $4\times4$ matrix $Q$ with positive diagonal and
$r^{-2}I\preceq Q^TQ\preceq r^2I$ satisfies
\begin{equation}\label{eq:eta}
 \norm{Q-I}_F\le\sqrt2\,r^3(r^2-1)<\eta:=\frac9{800}.
\end{equation}
\end{lemma}
\begin{proof}
Put $G=Q^TQ$ and $E_G=G-I$. In dimension four,
$\norm{E_G}_F\le2(r^2-1)$. Along $G(t)=I+tE_G$, $0\le t\le1$,
let $\widehat R(t)$ be the upper positive Cholesky factor. Its smoothness follows
from the usual Cholesky recursion on the positive-definite cone.
Here $\widehat R(0)=I$, $\widehat R(1)=Q$, and
$r^{-2}I\preceq G(t)\preceq r^2I$ throughout the segment.
For $X=\widehat R'(t)\widehat R(t)^{-1}$, differentiation yields
\[
 X^T+X=\widehat R(t)^{-T}E_G\widehat R(t)^{-1}.
\]
The inverse of $X\mapsto X^T+X$ on upper triangular matrices takes the
strict upper part and half the diagonal of a symmetric matrix. Its
Frobenius bound is $1/\sqrt2$. Since
$\norm{\widehat R(t)}_2\le r$ and $\norm{\widehat R(t)^{-1}}_2\le r$,
\[
 \norm{\widehat R'(t)}_F\le\frac{r^3}{\sqrt2}\norm{E_G}_F
                  \le\sqrt2\,r^3(r^2-1).
\]
Integrating proves the first inequality. The second follows by squaring
positive sides: $2r^6(r^2-1)^2<(9/800)^2$.
\end{proof}

Let $C_0=109/1000$, the center allowance that Proposition~\ref{prop:center} below will establish
using only the center premises, independently of the transfer argument. The reference constructed below has
$z\le(3,4,3)$, so $\norm{\Zref^c}_2\le4$ and
$\norm{\sqrt m N_m^c}_2\le4+C_0$ for $m\ge128$.
Using~\eqref{eq:Q}, the identity
$QZQ^{-1}-Z=[Q-I,Z]Q^{-1}$ and Lemma~\ref{lem:gauge} give
\begin{equation}\label{eq:orbittransfer}
 \norm{\sqrt m\,(N_m(u,v)-N_m^c)}_F
 \le2\eta r(4+C_0),\qquad m\ge128.
\end{equation}
There is no accumulated-conjugator norm or observation-time factor in this
bound. The center estimate is its only numerical orbit input.

\section{Construction and stability of the references}\label{sec:reference}
\subsection{A common entrance construction}
The center reference alone does not establish the family normalization.
We construct every positive reference with estimates uniform on $\mathcal B$.
Put
\[
 h_1(\tau)=\frac{u^2}{4}e^\tau,\quad
 h_2(\tau)=\frac{v^2}{8}e^{3\tau/2},\quad \tau_s=-20\log2.
\]
At $\tau_s$ their largest values on the rectangle are
\begin{equation}\label{eq:cutoff}
 h_1\le\frac{66049}{4503599627370496}<2^{-35},\qquad
 h_2\le\frac{66049}{9223372036854775808}<2^{-46}.
\end{equation}
In particular, on $(-\infty,\tau_s]$ we have
$h_2<1/4$, $h_1+h_2/3<1/2<\log2$ and $2h_2/3<1/2<\log2$.
The inequality $\log2>1/2$ follows by integrating $1/x$ on $[1,2]$.

For a finite cutoff $T<\tau_s$, solve~\eqref{eq:LV} forward from
$(h_1(T),h_2(T),1)$. Positivity follows from its multiplicative form.
The box with upper corner $(3,4,3)$ is invariant: on each upper face
the corresponding derivative is nonpositive, and $(3,4,3)$ is an equilibrium.
Boundedness excludes finite-time blow-up in the forward direction.

Write $\zeta=z_3-1$. On $[T,\tau_s]$ bootstrap
$z_1\le2h_1$, $z_2\le2h_2$ and $0\le\zeta\le h_2$.
The face $\zeta=0$ has nonnegative derivative. Within the bootstrap,
\begin{align}\label{eq:bootstrap}
 \zeta'&\le-\zeta+(1+h_2)h_2,\nonumber\\
 \bigl(\log(z_1/h_1)\bigr)'&=-z_1+z_2/2,\\
 \bigl(\log(z_2/h_2)\bigr)'&=-z_2+z_1/2+\zeta/2.\nonumber
\end{align}
Convolution of the first inequality from $\zeta(T)=0$ gives
\[
 0\le\zeta(\tau)\le\frac{1+h_2(\tau)}{5/2}h_2(\tau)
                      \le h_2(\tau)/2.
\]
Integrating the logarithmic identities, using the exponential forms of
$h_1,h_2$, gives
\begin{equation}\label{eq:entrancebounds}
 \begin{split}
 h_1e^{-2h_1}&\le z_1\le h_1e^{2h_2/3},\\
 h_2e^{-4h_2/3}&\le z_2\le h_2e^{h_1+h_2/3}.
 \end{split}
\end{equation}
For example, $\int_T^\tau2h_1\le2h_1(\tau)$ and
$\int_T^\tau h_2\le(2/3)h_2(\tau)$ supply the first pair.
The strict smallness conditions after~\eqref{eq:cutoff} improve both upper
bootstrap bounds. Together with the improved $\zeta$ bound, this excludes
a first exit before $\tau_s$.

The bounds in~\eqref{eq:entrancebounds} are uniform in the finite cutoff
$T$ and in the input rectangle. They therefore pass to the compactness limit.
On each bounded time interval, all sufficiently early cutoff solutions
and their derivatives are uniformly bounded by the invariant box and its
polynomial vector field. Compactness and a diagonal subsequence as
$T\to-\infty$ therefore give an entire solution. The lower bounds
in~\eqref{eq:entrancebounds} ensure positivity in the past, and positive
multiplicative evolution preserves it forward. These bounds also give
exactly the past ratios in~\eqref{eq:LV}. The box bound $z\le(3,4,3)$
passes to the limit. Thus the cutoff is only a device for existence; it
does not replace the prescribed entire reference by a numerical ODE start.

\subsection{Non-expansion and uniqueness}
For two positive solutions write $U=\log z$, $\widetilde U=\log\widetilde z$
and $\theta=U-\widetilde U$. Their logarithmic equations give
\begin{equation}\label{eq:nonexpansion}
 \frac12\frac{d}{d\tau}\kn{\theta}^2
 =-\sum_i \theta_i(e^{U_i}-e^{\widetilde U_i})\le0.
\end{equation}
The sign follows coordinatewise from monotonicity of the exponential.
Two positive entire solutions with the same entrance normalization have
$\theta\to0$ in the past. Applying~\eqref{eq:nonexpansion} from an arbitrarily
early finite time proves equality at every later finite time. This proves
uniqueness among all positive entire solutions with~\eqref{eq:LV}, without
an extra rate assumption.

For a family reference and the center reference, the past difference is
instead $(2\log\alpha,2\log\beta,0)$. Since
$|\log\alpha|,|\log\beta|\le\log r\le r-1=1/255$,
the displayed $K^{-1}$ gives
\begin{equation}\label{eq:logdifference}
 \kn{U(\tau;u,v)-U^c(\tau)}^2\le\frac{22}{255^2}
 \quad\hbox{for every finite }\tau.
\end{equation}
Here $22=4(3/2+2+2)$ bounds the two diagonal terms and their cross term.
Taking the past limit in~\eqref{eq:nonexpansion} is legitimate because the
entrance coefficients specify a finite logarithmic limit.

\subsection{Return to first links}
For $F(U)=2e^{U/2}$, applied componentwise, the derivative is
$DF(U)=\operatorname{diag}(\sqrt{z_i})$. Every point on the logarithmic
segment between the references has normalized squared links bounded by
$(3,4,3)$. Put $W=\operatorname{diag}(3,4,3)$. For every real $\theta$,
\begin{equation}\label{eq:SOS}
 \theta^T(6K^{-1}-W)\theta
 =\frac32(\theta_1-\theta_3)^2+\frac12(3\theta_1+4\theta_2+3\theta_3)^2\ge0.
\end{equation}
Consequently $\norm{DF(U)\theta}_2^2\le6\kn{\theta}^2$ along that segment.
Integrating the derivative and using~\eqref{eq:logdifference} proves
\begin{equation}\label{eq:refdifference}
 \norm{\Zref(\tau;u,v)-\Zref^c(\tau)}_F
 \le\frac{\sqrt{132}}{255}<E_{\mathrm{ref}}:=\frac{23}{500}.
\end{equation}
Only bidiagonal entries occur, so the vector and matrix Frobenius errors
coincide here. This comparison is uniform in time and on the whole rectangle.

\section{A sharper bound from the retained center certificate}\label{sec:center}
The published center conclusion $21/100$ is too large for the present
transfer budget. We use its underlying premises, not a claim that this
headline bound is already uniform. This section derives the auxiliary
center allowance $C_0=109/1000$ while leaving that publication unchanged.

\subsection{Exact imported premises and their scope}\label{subsec:centerpremises}
Put $M=65536$ and ${q_{\mathrm{in}}}=M+1=65537$. For the center tail use
\begin{equation}\label{eq:tailcoords}
 \begin{gathered}
 Z_q=\sqrt q\,N^c_{q-1},\qquad
 (Z_{12},Z_{23},Z_{34})=(\xi_1,\xi_2,\xi_3),\\
 (Z_{13},Z_{24},Z_{14})=(a\xi_1\xi_2,b\xi_2\xi_3,\chi\xi_1\xi_2\xi_3),
 \qquad s_q=|a|+|b|.
 \end{gathered}
\end{equation}
The shifted normalization makes the center one-step comparison run from
$\log q$ to $\log(q+1)$ with step $h_q=\log(1+1/q)$. It matches the
reference at $\log q$; the return to the requested time $m=q-1$ is
kept explicit in Section~\ref{sec:centerreturn}.
The symbols $\xi_1,\xi_2,\xi_3$ are the center's scaled first links, called
$x,y,z$ in the center companion. The symbol $\chi$ is its third ratio,
called $c$ there. The higher part $Z_{q,\mathrm{hi}}$
consists of entries $(1,3),(2,4),(1,4)$ only. Let
\[
 e_q=\kn{\log(Z_{q,i,i+1}^2/4)_{i=1}^3-\log z^c(\log q)}.
\]
The imports from the exact Version 1 center article and support
\cite{Center} are as follows.

\begin{enumerate}
\item Section 7 of that article supplies ball-enclosure coverage of every
integer $128\le m\le M$, all $65409$ of them, with error below
$341/10000$. Its finite matrix steps use residual-certified positive
square roots, positive Cholesky factors and triangular solves; its reference
enclosures include the entrance error and a controlled ODE propagation.
The actual finite receipt was generated at $8192$-bit arithmetic precision.
\item Sections 5--6 and Appendix A give the whole-chart coefficient and
remainder bounds, and the simultaneous first-exit proof that the center
orbit stays in
\begin{equation}\label{eq:chart}
 \frac52\le\xi_1,\xi_3\le\frac{15}4,\quad
 3\le\xi_2\le\frac{17}4,\quad
 |a|,|b|\le\frac1{100},\quad |\chi|\le\frac1{1000},\quad
 q^{-1/2}\le\frac1{256}
\end{equation}
for every $q\ge {q_{\mathrm{in}}}$. The established chart membership uses the older,
weaker bounds. The improvements below are consequences within it; they
are not used circularly to obtain membership.
\item The same retained entry enclosure permits the sharper coarsenings
\begin{equation}\label{eq:entry}
 e_{q_{\mathrm{in}}}\le\frac1{8000},\qquad s_{q_{\mathrm{in}}}\le\frac{93}{25000},\qquad
 |\chi_{q_{\mathrm{in}}}|<\frac1{400000}.
\end{equation}
The parsed ball upper endpoints are below $0.000113058$ and $0.003718965$
for the first two quantities. The pair-ratio coarsening and several later
margins are tight: they use the full rigorous endpoints and exact rational
inequalities, never rounded decimal summaries. These decimal summaries are not the rational
premises; the checker reads rational centers and radii from the actual receipt.
\item Section 6.1 gives, on that chart,
\begin{align}\label{eq:recurrences}
 s_{q+1}&\le\left(1-\frac3{2q}\right)s_q+\frac52q^{-3/2},\\
 |\chi_{q+1}|&\le\left(1-\frac5{2q}\right)|\chi_q|
            +\frac65\frac{s_q^2}{q}+\frac1{15}q^{-3/2},\nonumber\\
 \norm{Z_{q,\mathrm{hi}}}_F^2&\le\frac Lq+\frac J{q^2},\qquad
 L=\frac{13070025}{8192},\quad J=\frac{365765625}{2048}.\nonumber
\end{align}
Sections 5.2 and 6.2 give the logarithmic local remainder
$c_{\mathrm{rem}}q^{-3/2}+57q^{-2}$, where $c_{\mathrm{rem}}=11/5$.
\end{enumerate}
These are explicit finite and analytic dependencies, not consequences of
hash matching. Section~\ref{sec:certificates} binds the actual receipts and
describes the carried computation. The proof here does not independently
rederive the center's square-root enclosure implementation or whole-chart
coefficient calculation.

\subsection{A uniform envelope for the higher ratios}
For $q\ge k\ge {q_{\mathrm{in}}}$, the factors in
$P(k,q)=\prod_{j=k}^{q-1}(1-3/(2j))$ are nonnegative. The empty product is
one. Since $\log(1-t)\le-t$ and
$\sum_{j=k}^{q-1}j^{-1}\ge\int_k^q dx/x$,
$P(k,q)\le(k/q)^{3/2}$. Variation of constants in~\eqref{eq:recurrences}
therefore gives
\[
 s_q\le({q_{\mathrm{in}}}/q)^{3/2}s_{q_{\mathrm{in}}}+
       \frac52q^{-3/2}\sum_{j={q_{\mathrm{in}}}}^{q-1}(1+1/j)^{3/2}.
\]
For $0\le t\le1$, squaring positive sides proves
$(1+t)^{3/2}\le1+2t$. With
\[
 A_s=\frac52(1+2/{q_{\mathrm{in}}}),\qquad
 B_s=A_s-\frac{93}{25000}\frac{131073}{512},\qquad X=q/{q_{\mathrm{in}}},
\]
we have $\sqrt {q_{\mathrm{in}}}<131073/512$ and obtain
\begin{equation}\label{eq:envelope}
 s_q\le {q_{\mathrm{in}}}^{-1/2}\left(A_sX^{-1/2}-B_sX^{-3/2}\right).
\end{equation}
The exact inequalities $B_s>0$ and $3B_s/A_s>1$ put the maximum on
$X\ge1$ at $X=3B_s/A_s$. Its square is $4A_s^3/(27B_s)$.
As ${q_{\mathrm{in}}}>M$, rational arithmetic proves
\begin{equation}\label{eq:ratiosmall}
 s_q^2\le\frac{4A_s^3}{27B_sM}<\left(\frac3{625}\right)^2.
\end{equation}
The second recurrence then preserves $|\chi_q|\le1/8192$, since its entry
is smaller, its coefficient on $|\chi_q|$ is nonnegative, and
\[
 \frac65\left(\frac3{625}\right)^2+\frac1{15\cdot256}
       <\frac{5}{2\cdot8192}.
\]
The path-product bounds $\xi_1\xi_2,\xi_2\xi_3\le255/16$ and
$\xi_1\xi_2\xi_3\le3825/64$ yield
\begin{equation}\label{eq:H0}
 \norm{Z_{q,\mathrm{hi}}}_F^2\le
 \mathcal E_{\mathrm{hi}}:=\left(\frac{255}{16}\frac3{625}\right)^2
       +\left(\frac{3825}{64\cdot8192}\right)^2.
\end{equation}
Here $a^2+b^2\le(|a|+|b|)^2$ accounts for the two second-superdiagonal
entries. The bound is uniform; the decaying bound in~\eqref{eq:recurrences}
is retained separately for summing the forcing.

\subsection{Retain the sharper forcing coefficient}
For normalized first-link squares $w_i=Z_{i,i+1}^2/4$, the higher-entry
forcing in the logarithmic field is, as derived in \cite[Section 6.2]{Center},
\[
 \phi=(-E_{13}-E_{14}+E_{24},-E_{13}-E_{24},E_{13}-E_{24}-E_{14})/8,
 \quad E_{ij}=Z_{ij}^2.
\]
Each coefficient column of $(E_{13},E_{24},E_{14})$ has $K^{-1}$-norm $1/4$.
Because these squared entries are nonnegative, it follows that
\begin{equation}\label{eq:quarter}
 \kn\phi\le\frac{E_{13}+E_{24}+E_{14}}{4}
             =\frac14\norm{Z_{q,\mathrm{hi}}}_F^2.
\end{equation}
The published tail proof weakened this factor to one. To see why it can
be retained, let $U_q=\log(Z_{q,i,i+1}^2/4)_{i=1}^3$, let
$f(U)=\mathbf1-Ke^U$ and write $\Psi_h$ for its exact flow.
The center's logarithmic matrix increment has leading term $q^{-1}g_2$,
where $g_2=f(U_q)+\phi$. For $h_q=\log(1+1/q)$,
\[
 q^{-1}g_2-h_q f(U_q)=(q^{-1}-h_q)g_2+h_q\phi.
\]
Thus $\phi$ enters the local defect only as $h_q\phi$ in the
$K^{-1}$ norm. The series remainder and the flow/time-step remainder are
bounded separately by $c_{\mathrm{rem}}q^{-3/2}$ and $57q^{-2}$; these
terms exclude $h_q\phi$. This is precisely the decomposition in
\cite[Section 6.2, after (6.5) and in (6.6)]{Center}.
Retaining~\eqref{eq:quarter} gives
\begin{align}\label{eq:localdefect}
 \varepsilon_q^{\mathrm{loc}}
 &:=\kn{U_{q+1}-\Psi_{h_q}(U_q)}\nonumber\\
 &\le\frac{h_q}{4}\norm{Z_{q,\mathrm{hi}}}_F^2
       +c_{\mathrm{rem}}q^{-3/2}+57q^{-2},\\
 e_{q+1}&\le e_q+\varepsilon_q^{\mathrm{loc}}.\nonumber
\end{align}
The last inequality uses~\eqref{eq:nonexpansion} to compare the two exact
flows over the same step; previous logarithmic error is not amplified.
The tail sums, starting at ${q_{\mathrm{in}}}=M+1$, are bounded by
$1/M$, $1/(2M^2)$ and $2/\sqrt M$ for powers $2,3,3/2$, respectively.
Together with~\eqref{eq:entry} they give, at every later knot,
\begin{align}\label{eq:E}
 e_q\le E_0&:=\frac1{8000}+\frac L{4M}+\frac J{8M^2}
             +\frac{2c_{\mathrm{rem}}}{256}+\frac{57}{M}\\
 &=\frac{213513314046101}{8796093022208000}<\frac1{20}.\nonumber
\end{align}

\subsection{Return to the original time}\label{sec:centerreturn}
On the center chart, the derivative of the link map $2e^{U_i/2}$ is at
most $17/8$. As $\lambda_{\max}(K)<2$, the squared first-link Frobenius
error is at most $(289/32)E_0^2$. Actual and reference first links both lie
in the chart, so their logarithmic interpolation has this derivative bound.
The higher entries occupy disjoint Frobenius coordinates. Thus
\[
 \norm{Z_q-\Zref^c(\log q)}_F
       \le\sqrt{(289/32)E_0^2+\mathcal E_{\mathrm{hi}}}.
\]
The desired orbit is at $m=q-1$, not at $q$. The original conversion
\cite[Section 6.4]{Center} costs at most $179/M$: $\norm{Z_q}_F<7$
gives a scaling cost $7/(2m)$. For the reference, $z\le(3,4,3)$ bounds
the absolute logarithmic squared-link rates by $4$, so
$\norm{(\Zref^c)'}_F\le2\norm{\Zref^c}_F\le2\sqrt{40}<14$.
The inherited allowance uses the larger speed bound $175$, giving
time-change cost at most $175/m$. Their sum is below $179/M$.
We retain this conservative allowance, without silently identifying the two
time conventions.

Exact arithmetic verifies
\begin{equation}\label{eq:centercheck}
 \frac{289}{32}E_0^2+\mathcal E_{\mathrm{hi}}
 <\left(\frac{109}{1000}-\frac{179}{M}\right)^2,
 \qquad \frac{109}{1000}>\frac{179}{M}.
\end{equation}
Taking positive square roots and adding the time conversion proves the
following auxiliary result for $m\ge M$. The finite bound $341/10000$
from the imported computation covers the remaining times.

\begin{proposition}[Improved center allowance]\label{prop:center}
Under the retained center premises above, for every integer $m\ge128$,
\[
 \norm{\sqrt m\,N_m^c-\Zref^c(\log m)}_F\le C_0=109/1000.
\]
\end{proposition}

\section{Composition of the uniform bound}\label{sec:finish}
The three comparisons now have distinct roles: Proposition~\ref{prop:center}
controls the center error, \eqref{eq:orbittransfer} moves the discrete orbit,
and~\eqref{eq:refdifference} moves its reference. For every input in
$\mathcal B$ and every integer $m\ge128$, the triangle inequality yields
\begin{align}\label{eq:composition}
 \norm{\sqrt m\,N_m(u,v)-\Zref(\log m;u,v)}_F
 &\le C_0+2\eta r(4+C_0)+E_{\mathrm{ref}}\\
 &=\frac{526607}{2125000}<\frac14.\nonumber
\end{align}
The margin below $1/4$ is $4643/2125000$.
The allowances in this composition are displayed separately below; the
decimal values are summaries of the exact expressions.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule Comparison & Allowance & Approximate size\\
\midrule
Center orbit to center reference & $C_0=109/1000$ & $0.109$\\
Family orbit to center orbit & $2\eta r(4+C_0)$ & $0.092815$\\
Family reference to center reference & $E_{\mathrm{ref}}=23/500$ & $0.046$\\
\bottomrule
\end{tabular}
\end{center}
This proves the candidate assertion of Theorem~\ref{thm:main} from its stated
center premises and the analytic lemmas. Continuum coverage comes from the
order comparison and reference non-expansion, not from a mesh of inputs.
The center's finite-to-infinite argument remains an explicit dependency;
no independent family tail-entry test is assumed.

\section{Certificate contracts and verification scope}\label{sec:certificates}
The accompanying support contains the exact center article and its complete
published support, together with the small receipts needed for a quick audit.
The finite receipt covers exactly $128,\ldots,65536$. The whole-chart
receipt records uniform local coefficient/remainder bounds; the companion's
written first-exit argument supplies the infinite-time membership implication.
Neither receipt by itself establishes that implication.

The new standard-library checker \nolinkurl{code/check_transfer.py} verifies
the frozen domain, receipt identities, coverage counts and successful-stage
flags; parses the sharper entry coarsenings as rational bounds; and checks
the positive domains of norm allowances, the scalar envelopes,
the common entrance cutoff, the weighted matrix identity~\eqref{eq:SOS},
the center margin~\eqref{eq:centercheck} and the final composition.
It also checks the printed sharper third-ratio entry bound, not only the
weaker allowance needed for its induction.
Its fourteen altered-witness controls reject deliberately invalid inputs.
Seven additional import-contract tests alter coverage, binding or entry records while
updating their local checksum ledger; these tests check semantic rejection
rather than only checksum mismatch.

This is exact conditional arithmetic, not a formal verification of the
analytic proof. The order lift, Cholesky differential estimate, construction
of the references and analytic-to-enclosure reductions are written
mathematical arguments. The inherited ball library and its enclosure
implementation remain part of the trust base. A completed six-stage center
reproduction is carried forward at its actual scope; preparing this note did
not rerun the long center orbit or produce an independent rigorous second
implementation. In particular, replaying the rational checker is not
described as a new finite-orbit computation.

The Verification and Reproducibility Report in the support gives a claim-to-
premise map and three separate routes: inspect the proof, replay the quick
checks, and regenerate the decisive center computation. The latter requires
the inherited arithmetic dependencies and substantially more time. The
exact input bindings and measured reproduction costs are detailed there.
Hashes establish file identity, not mathematical truth.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Scope and further directions}
The claim covers real joins in the one closed rectangle~\eqref{eq:box},
blocks $(1,1,2)$, the gauge~\eqref{eq:map}, and every integer $m\ge128$.
It uses the input's own positive bidiagonal reference with~\eqref{eq:LV}.
The general matrix-order mechanism is a tool in this proof; this note does
not evaluate bounds for other boxes or block sizes. Enlarging the rectangle,
improving the lower observation time, or constructing an independent rigorous
center producer would require separate work. No optimality of the allowance
or the box width is claimed.

\subsection{Research standard, status and verification}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version 2.6, editorial edition 2 \cite{AIMR}. The principal result IB-T1
and its new supporting deductions retain provisional candidate status.
The written proof and exact conditional arithmetic provide substantive
support, but the complete claim has neither formal verification nor recorded
human mathematical examination. Claude's adversarial review and fresh-context assessment of the first draft
were followed by a same-conversation, proof-aware readback of Draft 2.
The readback confirmed the required repairs and found no regression.
Its unchanged-scope evidence carries into this editorial revision; the linked
report records the examined editions and their trust limits.
The support's Research Assurance Record maps this status to the precise
premises and remaining trust assumptions. It is not external accreditation.

\subsection{AI assistance and actual human assessment}
Robert Barritz directed the scope, commissioned the investigation and its
checks, and retains responsibility for release and corrections. OpenAI's
Codex assisted substantively with proof development, programming, literature
assessment, checking and exposition. Claude (Anthropic) provided adversarial AI review of the first draft and a
focused, proof-aware readback of Draft 2, accepting the inherited center
computations on trust. No human mathematical examination of IB-T1 is recorded.
The original fresh-context assessment and the same-conversation readback are
distinct AI evidence, neither of which demonstrates human understanding.

\subsection{Tools and computational resources}
Python rational arithmetic checks the transfer composition; the inherited
center calculation uses rigorous ball enclosures with a stated
implementation trust base. LaTeX produces the reading copy. The quick
transfer checks require no solver, accelerator, network or AI service.
Detailed versions, measured costs, execution receipts and the deeper
reproduction recipe are in the accompanying report. No proof assistant is used.

\subsection{Reproducibility and supporting material}
The exact support is \suppname, Version 1, 4 November 2026. Its
\nolinkurl{START_HERE.md} and
\nolinkurl{report/VERIFICATION_AND_REPRODUCIBILITY_REPORT.md} distinguish
inspection, quick replay and inherited full regeneration.
The embedded reading PDF matches the separately supplied PDF; the source
and manifest identify this edition. The center dependency remains available
at \href{https://doi.org/10.5281/zenodo.23951829}{doi:10.5281/zenodo.23951829}.

\subsection{Reuse and declarations}
Original text, code and data are offered under CC0 1.0 Universal.
Cited and other third-party materials retain their applicable rights and
notices. No third-party journal full text is redistributed with this note.

\subsection{Corrections}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Robert Barritz is responsible for handling
reports under the cited protocol. Released editions will be preserved and
substantive corrections linked to the versions they affect.

\end{document}